\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\usepackage{tikz}

\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\vis}{\mathrm{vis}}
\newcommand{\ran}{\operatorname{im}}
\newcommand{\PU}{\mathrm{PU}}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Instruments Before Local Tomography: Retaining and Replacing Physical Carriers},pdfsubject={QR21 v2. Operational quantum theory and local tomography},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Quantum Instruments Before Local Tomography\\[.15em] {\large Retaining and Replacing Physical Carriers}}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
A laboratory can return a measured carrier or supply a fresh one in the reported state. Can a reference tell the difference? We study a finite-dimensional causal theory with a two-site interaction that is reversible on the isolated pair. We assume jointly irreducible marginal slopes with setting dependence and nonnegative log-determinant curvature of the product probability table. Forward continuity and the semigroup law through three sites suffice to implement every finite quantum instrument on the product statistics by a physical projection. A second construction returns the visible output to the original carriers. Reversibility through one site beyond the old register suffices to preserve all extra coordinates, and examples show why this additional site matters. Implementations are limits of normalized instruments. With the extra coordinates preserved, the distance to the entire class of instruments whose outputs are invariant under projection after the outcome is forgotten equals the distance from the through wire to the projection. The competing instrument may read the extra coordinates and report them. We give a sharp bound for approximate output invariance and show how fixed reference sizes can change the comparison.
\end{abstract}

\section{Introduction}
A laboratory measures a system in an orthonormal basis and reports the result. It may return the measured carrier or prepare a fresh one in the reported state. On the isolated input the two instruments agree even branch by branch. Can a second laboratory holding a reference detect the replacement?

Consider a bit attached to each carrier. A single bit is always fair, but two carriers can have equal or opposite bits. An experiment can compare the bits without learning an absolute value. Replacing one carrier breaks this correlation even if every entry of its visible density matrix is reproduced. Section~\ref{sec:examples} makes this example precise and computes the distinguishing advantage when each bit can be read only once and with noise.

\paragraph{The main comparison.}
Write $J(\Phi)$ for an implementation of a quantum instrument $\Phi$ which projects onto the elementary product statistics. Write $K(\Phi)$ for one which preserves the remaining coordinates. For $b$ active sites set $P_b=J(\id_b)$. Under the reversible placement hypothesis below we prove
\[
 \inf_{T:\,P_b\overline T=\overline T} d_{\rm obs}(K(\Phi),T)
 =d_{\rm obs}(K(\Phi),J(\Phi))
 =d_{\rm obs}(\id_b,P_b).
\]
The competitor $T$ has the same input, output and public labels. It may use information that the projection would erase, even to decide which label to report. Write $\overline T=\sum_j T_j$ for the channel obtained by forgetting the label. Only this channel must be unchanged by output projection beside every reference. The distance is the supremum of the absolute probability difference in a single use with arbitrary finite references. Its value is independent of $\Phi$. For the lower bound we store the visible input elsewhere, let the device act on blanks, forget the label and reset the visible output. Even a target with constant visible output suffices.

\paragraph{Relation to earlier work.}
Locally tomographic shadows \cite{shadow} collect local statistics and restrict processes to respect the resulting indistinguishability. Universal extensions provide a route to finite process tomography without the assumption of local tomography \cite{universal}. Other approaches change the composition of quantum systems by adding latent degrees of freedom \cite{erba}, or restrict the available operations by symmetry \cite{twirl}. We ask which maps on the product statistics the original laboratory can implement at the prescribed outcome probabilities. Compression of an arbitrary branch need not respect composition.

The equation $P_c T P_b=T$ is the familiar condition on morphisms in the splitting of causal idempotents \cite{split}. Discard-preserving projections also appear in descriptions of hyperdecoherence \cite{schmid}. Here the projection is derived from the contact, in normalized closure. We assume neither purification nor the requirement in \cite[Definition~4.1]{leeselby} that pure states of the projected theory be pure in the full theory. For instance, a pure visible pair in Section~\ref{sec:examples} is inserted with a mixed edge.

The local inputs from \cite{qr11} concern the single wire and the isolated pair. The construction of projected instruments and the comparison of two realizations under reversible placements originate in \cite[Section~69, especially 69.37, 69.64--69.70]{unified}. There forward placements were assumed at all finite widths. We isolate the three-site assumption for the projected instruments. For the second realization we replace the dilation-dependent schedule of \cite[69.78--69.79]{unified} by two fixed passes that work for all instrument sizes on a given list. This gives a finite-width statement with a matching obstruction.

The main discrimination question goes beyond comparing two specified implementations. Distance to channels that destroy a resource is an established measure of resource preservation \cite{hsieh}. Here the condition on outputs includes all correlations with idle systems, and we evaluate the infimum exactly. The usual one-use tester construction \cite{ziman} handles comparisons \emph{within} a fixed implementation. Recovering the through wire or its projection is the additional step that gives the distance to the entire competing class.

\paragraph{Proof structure.}
Theorem~\ref{thm:projection} uses only the pair representation. Lemma~\ref{lem:drift} identifies the first derivative with the outgoing probe retained. Theorem~\ref{thm:retain} uses that derivative on larger registers to move visible data off the old carriers and back. Corollary~\ref{cor:one} and Theorem~\ref{thm:distance} give qualitative and quantitative tests for local tomography. Corollary~\ref{cor:budget} treats approximate invariance. Proposition~\ref{prop:sharp} shows the width obstruction. Appendix~\ref{app:filters} proves the representation needed beyond the pair.

\section{Systems, tests and assumptions}\label{sec:assumptions}
We work in the finite-dimensional causal operational framework of \cite[Appendix~A]{nakahira} as in \cite{qr11}. Each system $F$ has a proper state cone in its real span $V_F$, a deterministic effect $u_F$ and a compact normalized base $\Omega_F$. All points of the base are preparations. Physical effects separate states. An instrument is a jointly allowed finite test. Its branches act positively with every reference and their sum is deterministic. These conditions alone need not imply that a test is allowed. The output mass is the branch probability. Effects are branches with trivial output. We allow the trivial system, discarding, permutations, sequential and parallel composition, arbitrary finite classical mixtures, conditioning and coarse-graining. Some type has two perfectly distinguishable states. Parallel composition is bilinear on events and obeys interchange with sequential composition. Disjoint operations commute, independent probabilities multiply and deterministic effects multiply on composites. A binary effect can be grouped with its complement, and normalization is unique. Events are compared with every idle reference present.

Let $A$ be a wire with $V=V_A$ of dimension greater than one. Put $V_n=V_{A^n}$, $u=u_A$, $W=\ker u$ and $V_0=\R$. We consider registers of wires. For conclusions about arbitrary references we take every type to be a factor of such a register up to reversible identification. One can append an independent complementary system and discard it at the end.

\paragraph{Two maps at a cut.}
Working over $\R$, write
\[
 V_F\otimes V^{\otimes b}
 \ \xrightarrow{\ i_{F,b}\ }\ V_{FA^b}
 \ \xrightarrow{\ \pi_{F,b}\ }\ V_F\otimes V^{\otimes b},
 \qquad \pi_{F,b}i_{F,b}=I .
\]
The first map inserts independently prepared systems. The second records the probabilities of one arbitrary effect on $F$ together with elementary effects on the $b$ wires. These probabilities are multilinear in the effect rows by conditioning on all but one outcome. Appending the other preparations to an arbitrary effect gives the corresponding statement for inputs. Separation and factorization on independent inputs prove the identity. We write $i_b,\pi_b$ for the trivial reference, $S_b=\ran i_b$ and $\boxtimes$ for independent preparation. Local tomography means that product effects separate states at every cut. It is equivalent on these registers to $S_b=V_b$ for all $b$. In one direction iterate the cuts. In the other direction elementary product effects already separate and may be grouped at any cut. For factors of registers, padding and subsequent discard give the same conclusion.

\paragraph{Two closures.}
An instrument tuple is in \emph{normalized closure} if each prescribed finite list of reference sizes admits simultaneous approximation of all branches by the same actual instrument at each step, in any fixed finite-dimensional operator norms. Types and labels are fixed and no branch is rescaled. For the auxiliary filter argument only, $\mathcal Q_N$ denotes the closure of the nonnegative multiples of one-wire event tuples on registers $1,\ldots,N$, using one common multiplier. Composition and nonnegative sums preserve this cone. For the sum, randomize the events with probabilities proportional to their multipliers before rescaling. At a finite cutoff a claim of implementation prescribes only the specified components of a tuple.

The following bound uses compatibility with discarding. For a branch $T:A^b\to A^c$ write $T^{[s]}$ for its action beside $s$ idle sites and $\Delta_s$ for discarding those sites. Interchange gives
\begin{equation}\label{eq:mass}
 u_{c+s} T^{[s]}=(u_cT^{[0]})\Delta_s,\qquad
 \|T^{[s]}\|\le C_{b,c,s}\|u_c T^{[0]}\|.
\end{equation}
Indeed, on a fixed basis of normalized joint inputs, each positive output is its mass times a member of a compact base, or zero. The first identity bounds these masses. Both assertions survive common rescaling and limits. Positivity by itself would allow the unrelated components $(0,\lambda I)$ at widths one and two, for arbitrary $\lambda>0$. We use \eqref{eq:mass} only at fixed widths, in particular to pass from $O(t^2)$ mass to $O(t^2)$ norm.

Channel tuples have compact closure. A destructive row has a unique action with any reference. In fact the probability against each reference row is found by conditioning on that reference row first, and such rows span. This also proves continuity of the extended action in the destructive row. For jointly approximable tuples with bounded isolated mass, a limit on fewer widths extends along subsequences to any finite larger list, possibly nonuniquely. Finite circuits of limits are approximated by choosing all internal accuracies at the widths used in that circuit and then taking a diagonal sequence. Neither a uniform bound on circuit length nor exact finite implementation is asserted.

\paragraph{Contact.}
Use one family of actual two-wire channels $T_t$, $t\ge0$. On the isolated pair it is a continuous semigroup starting at identity, with $T_t\Omega_{A^2}=\Omega_{A^2}$. Write $L$ for its generator. Require the following two tests.
\begin{enumerate}
\item On $W$ the two families
\[
 D_p x=(\id\otimes u)\pi_2 L(x\boxtimes p),\qquad
 E_p x=(u\otimes\id)\pi_2 L(p\boxtimes x)
\]
have no common proper nonzero real invariant subspace, with $p$ ranging over $\Omega_A$. At least one family varies on $W$.
\item Require $\ell''(0)\ge0$, where $\ell(t)=\log|\det(\pi_2T_t i_2)|$. Equivalently use the product probability table in bases of preparations and effects, dividing its determinant by the zero-time value.
\end{enumerate}
Write $\mathsf F_m$ if the placements through width $m$ start at identity and are continuous forward semigroups on the \emph{whole} register. Write $\mathsf R_m$ if in addition these maps are onto the normalized bases through that width. A subscript $\infty$ means every finite width. These are assumptions on base maps. We never assume that a physical inverse has been supplied. The isolated tests are understood in every result below. In particular $\mathsf F_3$ imposes no surjectivity on three wires. We impose no spanning or separation condition on the restricted preparations or readouts generated by the contact.

\begin{theorem}[Projected instruments]\label{thm:projection}
Assume $\mathsf F_3$. There are trace coordinates $V=\Herm_d(\C)$, $d\ge2$, in which the normalized base in $S_n$ is exactly the image under $i_n$ of the $d^n$-dimensional density matrices. Every $\pi_n z$ for a normalized state $z$ is a density matrix. For any physical instrument $T$ from $b$ to $c$ sites the maps $\pi_c T_j i_b$ form a quantum instrument. Conversely every finite quantum instrument $\Phi$ of that type has a simultaneous implementation in normalized closure given by
\begin{equation}\label{eq:J}
 J_F(\Phi_j)=i_{F,c}(\id_{V_F}\otimes\Phi_j)\pi_{F,b}.
\end{equation}
In particular $P_b=J(\id_b)$ is a channel in this closure and $P_{b,F}=i_{F,b}\pi_{F,b}$.
\end{theorem}

A quantum instrument means completely positive maps with trace-preserving sum, identified with their restrictions to Hermitian matrices. We use $\Ad_g(X)=gXg^*$ and $\mathcal L_H(X)=-i[H,X]$. A composition of two lifted operations in \eqref{eq:J} lifts the composition by $\pi i=I$. The identity for these operations is $P_b$. Its possible difference from the physical through wire is central to the paper.

\section{The contact with a fresh probe}\label{sec:drift}
We first give the precise local input and isolate a derivative that will be used twice. The proof of Theorem~\ref{thm:projection} uses this section only for $N=2$. At this stage no assumption is made about positivity of a general product probability table regarded as a joint matrix.

\begin{lemma}[Matrix coordinates and local filters]\label{lem:copies}
Let $N\ge2$ and assume $\mathsf F_{N+1}$. The one-wire ordered space is isomorphic to $\Herm_d(\C)$ with the positive semidefinite cone and trace normalization, $d\ge2$, and $\ell''(0)=0$. Simultaneously for $1\le n\le N$ there are real linear coordinates
\begin{equation}\label{eq:copies}
 V_n=V^{\otimes n}\otimes M_n,\qquad
 i_n X=X\otimes o_n,\qquad \pi_n=\id\otimes v_n,\qquad v_n(o_n)=1 .
\end{equation}
For each $g\in\C^{d\times d}$ the tuple acting by $\Ad_g$ on one visible matrix factor and by identity elsewhere belongs to $\mathcal Q_N$. We set $M_1=\R$ with $o_1=v_1=1$. With $A_0=\pi_2 L i_2$ one has
\[
 Li_2 X=i_2(A_0X)+X\otimes c,\qquad v_2(c)=0.
\]
Up to transposition on one factor at input and output, $A_0=\mathcal L_H$ with nonzero interaction part.
\end{lemma}
\begin{proof}
For $N=2$ use only the curvature and single-wire conclusions of \cite[Theorem~1]{qr11}, the Hamiltonian and lift statements of its Theorem~8 and the pair representation of its Theorem~10. The inequality $\ell^{\prime\prime}(0)\le0$ forces equality. Scalar multiples and limits allow singular $g$. No reconstruction conclusion requiring a spanning preparation or separating readout family is used. For $N>2$ we prove the simultaneous assertion in Appendix~\ref{app:filters}. The term involving $c$ concerns the isolated pair only.
\end{proof}

We call $M_n$ the record space. A record is an extra linear coordinate, with no assumption that it is a separately measurable classical label. Write $Y^{\vis}$ for a map on visible factors with identities on the rest. We use three consequences of the lemma.

\begin{lemma}[Pure marginals and nonsingular filters]\label{lem:fibre}
For any product $q$ of pure one-site projectors, the normalized states with those elementary marginals have the form $q\otimes h$ with $h$ in a single compact set $\mathcal H_n$ independent of $q$. This set spans $M_n$. A tuple in $\mathcal Q_N$ with isolated action $\Ad_g$, $g$ invertible, acts at each width by
\[
       (\Ad_g\otimes I_{\rm idle})\otimes R_n,\qquad
       R_no_n=o_n,\qquad v_n R_n=v_n .
\]
In particular the one-site projection in Theorem~\ref{thm:projection}, once constructed, acts only on records in these coordinates.
\end{lemma}
\begin{proof}
If a site has marginal $p$ pure, apply the congruence by $I-p+\epsilon p$. Its output mass is $\epsilon^2$. All components of order zero and one therefore vanish. This leaves only the $p$ block at that site. Repeat on all sites. Local unitary congruences and their inverses preserve mass and carry these sets onto one another. Rank-one filters $g=ab^*$ have visible action $X\mapsto aa^*\Tr(bb^*X)$. These maps span the full real endomorphism space since projectors span Hermitian matrices. Thus the identity on the register is a signed linear combination of products of these filters. Their nonzero positive outputs have pure elementary marginals, proving spanning.

For the last claim, apply the tuple to $q\otimes h$. After normalization the active marginal is the predicted pure ray. Each idle marginal stays pure, since conditioning a pure marginal gives a multiple of it. Indeed for each approximating rescaled event the two idle substates from the event and its complement add to a multiple of a pure state. Each lies on that closed ray, so the event substate does too in the limit, even for unbounded multipliers. The mass is determined by the active marginal. Undo the visible action linearly and contract with any record row. At fixed $h$ the resulting endomorphism of $V^{\otimes n}$ has every product projector as an eigenvector. Its eigenvalue is continuous on a connected set and belongs to a finite spectrum. Spanning gives a scalar endomorphism. Vary $h$ and the row to obtain the factorization. On independent inputs the record is $o_n$. Testing product outcomes, or just the output mass on $q\otimes h$, gives the second identity.
\end{proof}

\begin{lemma}[The outgoing probe]\label{lem:drift}
Fix an active old site, a port order and $n\le N$ under $\mathsf F_{N+1}$. Insert one fresh probe by $\iota=i_{A^n,1}$ and keep the entire old register in $\rho=\pi_{A^n,1}$. In the Hamiltonian orientation, transposing the probe coordinates if needed, the placed generator satisfies
\begin{equation}\label{eq:open}
 \rho L^{[n+1]}\iota=\mathcal L_H^{\vis}+I_{\rm matrices}\otimes B_n,
 \qquad B_no_n=0,\qquad v_nB_n=0 .
\end{equation}
The matrix $B_n$ is independent of the probe setting. In particular supplying a normalized setting $p$ and discarding the probe gives derivative
$Z_p=X_p^{\vis}+I\otimes B_n$, where $X_p$ is the appropriate marginal slope in physical coordinates.
\end{lemma}
\begin{proof}
For orthonormal probe vectors $x,y$, use input $xx^*$ and the squared amplitude of the bra $y^*+ta x^*$, $a\in\C$. Projector rows are in the closed rescaled effect cone by \cite[Lemma~4]{qr11}. At all widths the branch has expansion
\begin{equation}\label{eq:quadratic}
 t^2F_n(a)+O(t^3),\qquad
 F_1(a)=\Ad_{aI+D},\qquad D=-i(I\otimes y^*)H(I\otimes x).
\end{equation}
Indeed \cite[equation~(20)]{qr11} gives second-order agreement with the Hamiltonian comparison at every product probability zero. A moving test changes the difference only at order three since the first derivatives agree as maps. Pure data inputs and tests span. The mass estimate of Section~\ref{sec:assumptions} and right analyticity give the expansion on all the other registers. For each fixed $a$ divide all components by the same $t^2$ and let $t\downarrow0$. The tuple $F(a)$ belongs to $\mathcal Q_N$ and its quadratic term in $a$ is $|a|^2I$ on the whole tuple.

Suppose $D$ is nonscalar. For all but finitely many $a$, Lemma~\ref{lem:fibre} gives
\[
 F_n(a)=(\Ad_{aI+D}\otimes I_{\rm idle})\otimes R_n(a).
\]
Complexify real maps of Hermitian matrices by linearity, without assuming complete positivity. On the active superoperator apply the linear functional that evaluates its unnormalized Choi matrix on a vector orthogonal to $\operatorname{vec}I$ with inner product one against $\operatorname{vec}D$. It gives one on $\Ad_{aI+D}$ and zero on the identity superoperator. Hence $I_{\rm idle}\otimes R_n(a)$ agrees with an affine polynomial in $\Re a,\Im a$. The cubic terms in the product vanish, so this polynomial is constant. Comparing the quadratic terms gives $R_n(a)=I$. Polynomial continuation covers exceptional $a$. Frames giving nonscalar $D$ are dense by real analyticity on the connected space of orthonormal frames. Otherwise every off-diagonal block in every probe basis would be scalar. Taking superpositions makes all diagonal differences scalar as well, excluding an interaction. Thus the conclusion holds for every frame.

Subtract $\mathcal L_H^{\vis}$ from the left side of \eqref{eq:open}. Contract with any old input and old output row, leaving a linear map on the probe. At $xx^*$ the block on $x^\perp$ vanishes by the absence of a first-order term for orthogonal probe tests and polarization. Call the contracted difference $C$. For this difference the terms linear in $a,\bar a$ in the second-order test give
\[
          2\Re\big(\bar a\, y^* C(xx^*)x\big)=0.
\]
Indeed these are the cross terms between the moving row and the first derivative. The coefficient agreement just proved kills them on every extension used here. Taking $a=1,i$ gives both real components for every $y\perp x$. The map therefore sends each probe ray into its own line. Connectedness and spanning again give a scalar. Before contraction the difference is consequently an old map tensored with identity on the probe.

After discard this old map is $Z_p-X_p^{\vis}$. The Euler products of the fresh-setting channels give $\exp(sZ_p)$ in normalized closure for $s\ge0$. Its isolated component is unitary conjugation. Factor it by Lemma~\ref{lem:fibre} and differentiate at zero to obtain $I\otimes B_n$ and both null identities. The argument with the probe transposed uses simultaneous transposition of its input and test. On exchanging ports one can move the transpose to the probe by total transposition, which preserves Hamiltonian form.
\end{proof}

\section{The projected implementation}\label{sec:project}
\begin{proof}[Proof of Theorem~\ref{thm:projection}]
\emph{A pair gate at unit probability.}
Apply Lemma~\ref{lem:drift} with $N=2$ and both port orders. The Euler channels $\exp(sZ_p)$ generate a compact semigroup after taking closure on the one- and two-site tuple. Its elements factor into a visible unitary conjugation and a record map. Choose a minimum-rank element on the direct sum. A subsequence of its powers tends to an idempotent $E$ of the same minimum rank. Indeed bounded powers exclude nontrivial Jordan blocks on the unit circle, the other eigenvalues decay, and the finitely many phases return simultaneously. Its isolated component is identity, so it acts only on records and fixes the independent span.

On $\ran E$ the semigroup compressed on both sides by $E$ is a compact group. Minimum rank gives invertibility there and compactness excludes any singular limit, so powers give inverses. The product formula gives generators $E Z_p E$ on this image. Subtract two with the same port order. By Lemma~\ref{lem:drift} the resulting generator acts only on visible matrices. The space of traceless Hermitians yielding such commutator generators with zero record component is nonzero by variation. Taking brackets with all compressed Euler generators makes this space invariant under both slope families. Irreducibility makes it the full traceless space. Exponentiating and preceding by $E$ gives $g^{\vis} E$ for every one-site unitary conjugation $g$.

Place $E$ at both sites and write $Q=E_1E_2$. Interchange gives commutation. On $U=\ran Q$ we have the two groups of local rotations. We also have both signs of the flow generated by $QLQ$ there. Indeed the isolated pair automorphisms belong to a compact group, so negative times are limits of positive times on the pair \emph{before} compression. Now use $(Q\exp(\pm tL/k)Q)^k$ on $U$. Both limiting signs preserve the base in $U$, hence generate a compact group together with the local rotations after closure.

In this Lie algebra subtract the average of $QLQ$ under conjugation by the local unitary groups. On $S_2$ the term $Q(X\otimes c)$ of Lemma~\ref{lem:copies} cancels because it intertwines the rotations. The mean of the visible commutator is zero by averaging its Hamiltonian, also in the transposed orientation. Thus the difference preserves $S_2$ and acts there as $A_0$. The orbit of a nonzero traceless interaction spans the tensor product of the two traceless Hermitian spaces. Indeed each adjoint module is absolutely irreducible by simplicity of its complexification and the groups act independently. Together with local Hamiltonians these give all traceless Hamiltonians on the pair. Compare the qubit Hamiltonian simulation result of \cite{dodd90}. Preceding the group words by $Q$ gives normalized pair channels with these restrictions.

\emph{One orientation at all widths.}
Extend each pair limit to any finite list by compactness. For a product input every pair approximant acts on its two factors with the other settings inserted independently. Passing to the limit fixes its action on the entire span $S_n$, with range in $S_n$, regardless of the extension chosen elsewhere. Applying the argument to the inverse visible gate gives the inverse on that span. No continuity of a wider contact was used. On a tree, choose transpositions at vertices to make each edge ordinary. Attaching one new vertex at a time, use the two independent adjoint modules of the previous list and the new vertex as above. This generates all unitary conjugations on $S_n$ in the chosen orientation. Compactness again realizes their limits. Rotating a product ray gives every ray. A negative eigenvalue of a proposed state in $S_n$ could be rotated onto a product test, impossible by positivity and the closed rescaled projector rows. This identifies the base in $S_n$.

Suppose the original pair required one transpose. On the tree with edges $12,13$ transpose sites $2,3$. The $23$ marginal of the resulting triple base in original coordinates is the ordinary density-matrix base, because total transposition preserves it. Independent padding and discard identify this marginal with the base in $S_2$. Partial transposition does not preserve that base, as witnessed by the negative eigenvalue $-1/2$ for the partial transpose of a maximally entangled two-level projector. This contradiction gives the ordinary orientation on all registers.

\emph{A normalized basis measurement.}
Choose a finite separating measurement on one wire by mixing finitely many spanning binary tests and retaining the setting. Its outcome laws on the $d$ basis states are distinct. On $S_{m+1}$ use controlled shifts to copy a basis label onto $m$ fresh zero inputs and discard the original wire. On a matrix unit $|a\rangle\langle a'|$ the resulting map on the copies is $\delta_{aa'}(|a\rangle\langle a|)^{\otimes m}$. Measure the copies separately and report the basis label whose law is closest to the empirical frequencies. The error on each label tends to zero by the law of large numbers. Dephasing gives convergence of the entire measurement on the isolated wire. On every fixed extension this gives convergence by conditioning first on spanning rows of the other system. All $d$ decisions occur in one normalized measurement. This argument requires no prior joint readout assumption.

\emph{Teleportation at a cut.}
Prepare the state $i_2(|\phi\rangle\langle\phi|)$ with $|\phi\rangle=d^{-1/2}\sum_a|aa\rangle$. Use a visible pair gate and the preceding measurement to read the basis $(I\otimes U)|\phi\rangle$, with $U$ ranging over the $d^2$ shift and phase operators. On the first source wire and the incoming wire in that order, the corresponding bra leaves $U^*|\psi\rangle/d$ on the second source wire for input $|\psi\rangle$. Correct by $U$ \cite{bennett,wernertele12}.

To evaluate a branch beside $F$, expand the source projector as a real linear combination of independent preparations \emph{before} the measurement. For each term the measured source site gives a one-wire effect and the output is an independent setting. More explicitly, if $i_2(|\phi\rangle\langle\phi|)=\sum_l c_l\,a_l\boxtimes b_l$, a corrected branch on $z$ is
\[
 i_{F,1}\left[\left(\id_{V_F}\otimes
      \sum_l c_l\,\Ad_U(b_l)\,f_{U,a_l}\right)\pi_{F,1} z\right].
\]
Here $f_{U,a_l}$ is the input effect obtained by supplying $a_l$ to the measured source port, and the product of a column and a row denotes a rank-one map. The isolated calculation identifies the sum with $\id_V/d^2$, so each corrected branch is $P_{1,F}/d^2$. Destructive rows converge on extensions by the conditioning argument above. The expansion is only a linear calculation on the limit of physical experiments. Summing the actual normalized branches in the limit gives $P_{1,F}$. The source has an entangled visible state. The protocol transmits the visible input and need not transmit extra correlations. This is consistent with the obstruction for sources with separable shadow in \cite[Section~VI]{tnl}.

Apply this procedure to each active site in turn. Each step separates the refreshed site from the remaining register in the linear span of independent preparations and leaves the product table unchanged. Expansion at successive cuts gives exactly $P_{b,F}$, in any order. In particular $i_n\pi_n z$ is a state in $S_n$, proving positivity of $\pi_n z$ for every normalized $z$.

\emph{From states to instruments.}
On a visible input with $r$ additional reference sites, expand into a signed sum of independent factors. After a physical branch and product readout, its matrix action is $(\pi_c T_j i_b)\otimes\id_{V^{\otimes r}}$. The preceding positivity at the output applies to every input density matrix. Taking $r=b$ and a maximally entangled input proves complete positivity by the Choi criterion \cite{choi}. Discard gives trace preservation of the sum.

Conversely, for Kraus operators $A_{j\mu}$ of a finite instrument, the map $\psi\mapsto\sum_{j,\mu}A_{j\mu}\psi\otimes|j,\mu\rangle$ is an isometry. Pad to a common power of $d$, extend the isometry to a unitary, read the ancillary basis and group labels by $j$. These steps act as required on the independent span. Precede them by $P_{b,F}$. Expanding across that cut gives \eqref{eq:J} at the original branch weights. This proves the theorem.
\end{proof}

\paragraph{Which instruments does the projection select?}
For any instrument $T$ in normalized closure, of type $b\to c$, one has, branchwise and with every reference,
\begin{equation}\label{eq:fixed}
  P_c T_j P_b=J(\pi_c T_j i_b).
\end{equation}
Indeed $\pi_{F,c}T_{j,F}i_{F,b}=\id_{V_F}\otimes(\pi_c T_j i_b)$ first on independent preparations by interchange, then by linearity and passage to limits. The compressed branches form a quantum instrument by the preceding proof and closedness of the completely positive cone. Thus $J$ gives exactly the instruments unchanged by projection at both ends. Its inverse on this class is compression.

For an elementary illustration of the composition issue, the model in Section~\ref{sec:sharp} allows preparation of an occupied edge followed by its detection. The composed experiment succeeds with certainty. Inserting $P_N$ between the two operations makes the detection probability zero.

\section{Returning the output to the original carriers}
For $b$ active sites and $s$ idle sites let $n=b+s$. In \eqref{eq:copies} we put the active visible matrices first. We distinguish an invertible linear change of record, which suffices for distinguishing records, from leaving the record unchanged.

\begin{theorem}[A fixed exchange for every instrument]\label{thm:retain}
Fix $N\ge2$ and $1\le b\le N$. Under $\mathsf F_{N+1}$ there are nonsingular $R_{n,b}$ on $M_n$ for $b\le n\le N$, fixing $o_n$ and preserving $v_n$, such that \emph{every} finite quantum instrument $\Phi$ on $b$ sites has the simultaneous implementation
\begin{equation}\label{eq:R}
  \big(\Phi_j\otimes\id_{V^{\otimes s}}\big)\otimes R_{n,b}
\end{equation}
in normalized closure. The same record maps serve all outcomes, all instruments and all finite numbers of labels. Under $\mathsf R_{N+1}$ one may take $R_{n,b}=I$. Write $K(\Phi)$ for this latter implementation. Under $\mathsf F_\infty$ the nonsingular choices can be made consistently over all finite cutoffs, and under $\mathsf R_\infty$ the same holds for $K$.
\end{theorem}

\begin{proof}
\emph{Project only the fresh site.}
For one old active site and a fresh site use $\iota,\rho$ of Lemma~\ref{lem:drift}. The channel $P=\iota\rho$ is available by Theorem~\ref{thm:projection}. On the inserted space,
\begin{equation}\label{eq:pulse}
 (P e^{t L^{[n+1]}/k} P)^k\iota
 \longrightarrow
 \iota\big((\Ad_{e^{-itH}}\otimes I_{\rm idle})\otimes e^{tB_n}\big).
\end{equation}
In fact one step in inserted coordinates is $\rho\exp(t L^{[n+1]}/k)\iota$. Its expansion has linear term given by \eqref{eq:open} and remainder $O(k^{-2})$ for bounded $t$. The summands commute. A telescoping sum gives error $O(k^{-1})$ at fixed cutoff with ideal projections, as in repeated projection limits \cite{fl54}. For each finite $k$ approximate all the projections first. The probe may be correlated with the data at intermediate steps. The insertion space is a linear span and the equation holds on that whole space.

\emph{A finite word for visible exchange.}
Use \eqref{eq:pulse}, the Euler controls on the old site in both orders, and arbitrary rotations of the fresh site by \eqref{eq:J}. On the inserted space every instruction has a visible unitary component and an invertible record factor. In $G=\PU(d^2)$ the visible components of finite words form a dense semigroup $\mathcal S$. Indeed its closure is a group by compact recurrence. The marginal generators act irreducibly on traceless Hermitians, so the nonzero Lie algebra they generate, identified with a subspace of these Hermitians, is the full local algebra. The interaction and the two local groups then generate $G$ as in the pair argument.

Density alone could allow a singular limiting record action. We show that the exchange is a \emph{finite} product of the limiting instructions. Let $\mathfrak f$ be the fresh rotation algebra. The span of $\operatorname{Ad}^{\rm Lie}_w\mathfrak f$ for $w\in\mathcal S$ is the full Lie algebra by density and simplicity. Here $\operatorname{Ad}^{\rm Lie}$ denotes conjugation on the Lie algebra. Build a word with variable fresh rotations, initially identities. If its current value is $h$, append on the right a fixed word $w$ and a variable $\exp X$, $X\in\mathfrak f$. In the differential $\delta g\,g^{-1}$, with the new variable at $X=0$, all previous directions remain and the new ones are $\operatorname{Ad}^{\rm Lie}_{hw}\mathfrak f$. Whenever the existing span is proper some $w$ increases it. After finitely many steps the differential is onto. Thus $\mathcal S$ contains a nonempty open set $O$. For any $g\in G$ choose a member of $\mathcal S\cap gO^{-1}$ to obtain $g\in\mathcal S$.

\emph{Two passes.}
Choose one finite word for the visible swap, independently of the cutoff. The original carriers stay in their slots. Write $C_{i,n}$ for the record matrix of this word on old site $i$ with one fresh partner. It is a finite product of exponentials and hence nonsingular.

Append $b$ independent blanks. Exchange each old visible factor with its own blank in order $1,\ldots,b$. On the fresh list alone use $J(\Phi)$, then perform the same exchanges in the same order and discard the blanks. The visible exchanges of different pairs commute, so the second pass restores the output to the old slots. The record product is
\begin{equation}\label{eq:twopass}
                  R_{n,b}=(C_{b,n}\cdots C_{1,n})^2 .
\end{equation}
No commutation of record matrices is required. We write $K_R(\Phi)$ for the implementation \eqref{eq:R}. Only its middle operation depends on the instrument.

These \emph{limiting} instructions preserve the inserted span of $V_n\otimes V^{\otimes b}$ in $V_{n+b}$. Approximating circuits need not do so. For each instruction take a simultaneous subsequential limit on the finitely many larger lists before composing the limits. To check a pulse on one chosen pair, first take independent inputs on the other fresh sites and use interchange. Linearity then gives the same action on the entire inserted span, including entangled visible intermediates. Old Euler controls act on the old register with a separate fresh setting and extend in exactly this way. The middle operation uses \eqref{eq:J} with the whole old register as reference. Thus every differentiation on an arbitrary old input involves at most $N+1$ sites. The actual circuits obtained by diagonal approximation may use more sites.

\emph{Removing record motion.}
Under $\mathsf R_{N+1}$ simultaneous recurrence of the placed contacts gives both time signs before forming Euler products. Consequently $\exp(tB_n)$ for both signs maps $\mathcal H_n$ onto itself by Lemma~\ref{lem:fibre}, since the visible Euler action is local unitary. Automorphisms of this compact spanning set form a compact group, as both the matrices and their inverses are bounded. The tuple $(R_{n,b})_{b\le n\le N}$ belongs to the product of those groups. Choose positive integers $k_\ell$ for which $R_{n,b}^{k_\ell}\to I$ simultaneously. After the desired instrument, apply the one-outcome channel $K_R(\id_b)$ another $k_\ell-1$ times. Every branch then converges to the specified $K(\Phi_j)$ at its original weight.

The forward word is chosen solely in the visible group. Each one-probe limit has consistent restrictions, since the same approximants work on any given finite list and the coordinates of Appendix~\ref{app:filters} agree under restriction. In the reversible case the target is already prescribed on each list, so diagonal approximation gives the last assertion.
\end{proof}

\paragraph{A test at the largest width.}
There is a weaker sufficient condition for this repetition argument, refining the volume test in \cite[Proposition~69.85]{unified}. Let $\sigma$ label the two port orders. Restore the old site index $i$ in Lemma~\ref{lem:drift} and let
\[
 \gamma_{n,\sigma}=-\Tr_{\R}B_{n,i,\sigma}
       =-d^{-2n}\Tr_{\R} Z^{[n]}_{i,\sigma,p}.
\]
The two real operator traces agree after scaling because a Hamiltonian commutator has trace zero. Permuting old sites gives similar matrices, so the value is independent of $i$, and it is independent of the setting $p$ by the lemma. The Euler semigroup is bounded, hence $\gamma_{n,\sigma}\ge0$. Let $\tau_\sigma$ be the total duration in one exchange word of the compressed contacts and old Euler instructions with this port order. Fresh rotations contribute nothing. Taking determinants in \eqref{eq:twopass} gives
\begin{equation}\label{eq:loss}
        -\log\det R_{n,b}=2b\sum_\sigma\tau_\sigma\gamma_{n,\sigma}.
\end{equation}
In particular the determinant is positive.

For $n\le N$ the Euler flow at width $N$ leaves the insertion of $V_n\otimes V^{\otimes(N-n)}$ invariant. On this subspace it is the width-$n$ flow tensored with identity. The quotient flow is bounded, so the real trace of its generator is nonpositive. Trace additivity gives
\[
 \Tr_{\R} Z^{[N]}_{i,\sigma,p}\le
       d^{2(N-n)}\Tr_{\R} Z^{[n]}_{i,\sigma,p},
 \qquad \gamma_{N,\sigma}\ge\gamma_{n,\sigma}.
\]
It follows that $\det R_{N,b}=1$ suffices for simultaneous recurrence. Indeed all lower determinants are then one. The powers of each $R_{n,b}$ are bounded by the physical identity request $K_R(\id_b)$. Every eigenvalue must have modulus one, there is no Jordan growth and a subsequence of powers returns to identity simultaneously. Conversely such recurrence requires determinant one. Positive loss rules out this repetition procedure alone.

\paragraph{Compatibility at a cut.}
Use reference-first order for the cut maps. For $F=A^s$, $X=J,K_R$ or $K$ whenever available, one has
\begin{equation}\label{eq:intertwine}
 X(\Phi_j)_F\,i_{F,b}
 =i_{F,b}(\id_{V_F}\otimes\Phi_j),\qquad
 X(\Phi_j)_F P_{b,F}=J_F(\Phi_j).
\end{equation}
Indeed for an arbitrary reference state and independent active settings the circuit acts only on the active input. Its output there is $i_b$ applied to the prescribed matrix output, since $R_{b,b}o_b=o_b$. Extend by linearity and use the definition of $P_{b,F}$. At widths where the matrix decomposition holds for both lists, inserting blanks also intertwines any visible map on the old list with the same visible map on that list in the enlarged register. For local congruences this follows by independent insertion and simultaneous approximation in the rescaled cone. Products of their signed spans give every visible endomorphism by the rank-one argument in Lemma~\ref{lem:fibre}. This last statement is a linear identity, with no normalization claim for signed sums.

\begin{corollary}[One comparison with a certain outcome]\label{cor:one}
Assume $\mathsf F_\infty$. Fix a pure projector $\alpha$ and use \eqref{eq:R} for a one-site basis measurement containing $\alpha$, with branch $X\mapsto\alpha X\alpha$. On inputs with every elementary marginal $\alpha$, compare keeping the measured site after that outcome with discarding it and inserting an independent $\alpha$ after the same outcome. Equality for every such input and every final test at unbounded widths is equivalent to local tomography.
\end{corollary}
\begin{proof}
The branch is certain on these inputs. If local tomography fails, let $k$ be the first excess, meaning the least width with $S_k\ne V_k$. By Lemma~\ref{lem:fibre} there is a state $\alpha^{\otimes k}\otimes h$ with $h\ne o_k$. The first action leaves $R_{k,1}h\ne o_k$ since $R_{k,1}$ is nonsingular and fixes $o_k$. The second gives $o_k$ because the remaining $k-1$ sites have product spanning and pure marginals. A physical effect separates the outputs. At larger widths use the same implementation on the selected site and pad its witness with independent copies of $\alpha$. Interchange and final discard of the added sites recover the same two probabilities. Thus equality at any such width would imply equality at $k$. Conversely under local tomography there is only the independent state with these pure marginals, and the two actions agree.
\end{proof}

At a fixed width $n\ge2$ the same test also has a finite statement. Under $\mathsf F_{n+1}$, applying it to all pure-marginal inputs at that width gives equality for all readings exactly when $S_n=V_n$. In fact, any smaller first excess is detected by padding its witness, using the same word at the smaller width. Conversely, product spanning at $n$ implies product spanning below $n$ by padding and discard.

The comparison uses the specified implementation. A measurement that projects its input at the outset can erase the very record one wants to test. Even in the forward case nonsingularity says nothing about the availability of a physical inverse or a uniform lower bound on distinguishability.

\section{The distance between the two implementations}\label{sec:dist}
For two instruments $X,Y$ on $b\ge1$ sites with the same public labels, let
\[
 d_s(X,Y)=\sup_{z,(e_j)}
 \left|\sum_j e_j\big((X_j^{[s]}-Y_j^{[s]})z\big)\right|,
 \qquad
 d_{\rm obs}(X,Y)=\sup_{s\ge0}d_s(X,Y).
\]
Here $[s]$ denotes the action with $s$ idle sites, $z$ is any normalized joint input, and $e_j$ is a physical binary effect on the joint output chosen after reading $j$. With equal priors the supremum of success probabilities is $(1+d_s)/2$ at fixed $s$. A test may use limits of normalized instruments in its preparation and readout, by continuity of each probability at fixed width. No uniform approximation in $s$ is needed. Put
\[
   D_{b,s}=d_s(\id_b,P_b),\qquad D_b=\sup_{s\ge0}D_{b,s},
   \qquad \widehat\Phi(X)=\sum_j |j\rangle\langle j|\otimes\Phi_j(X).
\]
The hat denotes the ordinary quantum channel with the classical outcome retained. Fix a product of pure blank states $\tau$ on the active list and let $C_\tau(X)=\tau\Tr X$. Write $Q_{b,s}$ for $D_{b,s}$ with the input restricted to have active visible marginal $\tau$. There is no further restriction on the reference or on the joint records.

\paragraph{The competing class.}
For fixed type and labels let $\mathcal O$ consist of all instruments $T$ in normalized closure whose channel $\overline T=\sum_j T_j$ satisfies $P_b\overline T=\overline T$ beside every finite reference. We have the inclusions
\[
 \{J(\Psi)\}\ \subseteq\ \{T:P_bT_j=T_j\text{ for every }j\}
 \ \subseteq\ \mathcal O .
\]
Both can be strict in the mixed-edge model of Section~\ref{sec:examples}. On two active sites measure the internal edge, report the result and prepare a fixed independent pair. Each output is fixed by projection, yet the outcome probabilities can distinguish identical visible inputs, which no $J(\Psi)$ can do. Alternatively, discard the input and prepare fixed visible blanks with an edge in a uniformly random basis state, reporting its index. Only after forgetting the index is the edge maximally mixed. Nevertheless this second instrument belongs to $\mathcal O$.

\begin{theorem}[Single-use discrimination and replacement]\label{thm:distance}
Assume $\mathsf F_\infty$ and let $\Phi,\Psi$ be finite quantum instruments from $b$ sites to $b$ sites with the same labels.
\begin{enumerate}
\item Within a fixed implementation $X=J$ or $K_R$ of Theorem~\ref{thm:retain}, or $K$ when available,
\begin{equation}\label{eq:within}
 d_{\rm obs}(X(\Phi),X(\Psi))=\tfrac12\|\widehat\Phi-\widehat\Psi\|_\diamond .
\end{equation}
The equality already holds for $d_s$ if $s\ge b$.
\item For a fixed $s$ and any such $\Phi$,
\begin{equation}\label{eq:forwardgap}
 \inf_{T\in\mathcal O} d_s(K_R(\Phi),T)=0
      \quad\Longleftrightarrow\quad S_{b+s}=V_{b+s}.
\end{equation}
The equivalence also holds with competitors restricted to $J(\Psi)$. It only requires $\mathsf F_{b+s+1}$ when $b+s\ge2$, with $K_R$ specified through width $b+s$.
\item If $K$ is available on $b$ and $2b$ active sites with all finite references, in particular under $\mathsf R_\infty$, then
\begin{align}
Q_{b,s}&\le\inf_{T\in\mathcal O} d_s(K(\Phi),T)
 \le d_s(K(\Phi),J(\Phi))\le D_{b,s}\le Q_{b,s+b},\label{eq:finite}\\
 \inf_{T\in\mathcal O}d_{\rm obs}(K(\Phi),T)
 &=\inf_\Psi d_{\rm obs}(K(\Phi),J(\Psi))
 =d_{\rm obs}(K(\Phi),J(\Phi))=D_b .\label{eq:across}
\end{align}
The lower endpoint $Q_{b,s}$ is attained by the matched constant channels $K(C_\tau),J(C_\tau)$.
\end{enumerate}
The infimum over $\Psi$ runs over all quantum instruments of the indicated type. Already under $\mathsf F_3$ the projection distances satisfy
\begin{equation}\label{eq:amplify}
 \max\{D_1,1-(1-D_1^2)^{b/2}\}
 \le D_b\le\min\{1,bD_1\}.
\end{equation}
Under local tomography all these projection distances vanish. Otherwise $D_b$ tends to one exponentially fast.
\end{theorem}

\begin{proof}
\emph{Reduction of a physical test to a quantum test.}
Fix $z,s$ and a binary measurement $(e_{0|j},e_{1|j})$ for each $j$. For a completely positive map $T$ use the linear formula for $X(T)$ from the chosen implementation and consider the functional
\[
        T\longmapsto e_{a|j}\big(X(T)^{[s]}z\big).
\]
It is nonnegative on the whole completely positive cone. Indeed any such $T$ can be scaled to a branch of an instrument, and for $K_R$ the same $R$ works for every completion.

With the unnormalized Choi matrix
$C_T=\sum_{kl}|k\rangle\langle l|\otimes T(|k\rangle\langle l|)$
we may therefore write the functional as
$\Tr(H_{a|j} C_T)$ with $H_{a|j}\ge0$.
For each $j$ summing over $a$ gives $\Tr T(\rho)$, where $\rho$
is the visible active marginal of $z$. Hence
\[
          \sum_a H_{a|j}=\rho^{\mathsf T}\otimes I
          \quad\text{for every }j .
\]
This common normalization is essential when the outcome is public.

For completeness, put $B=\sqrt{\rho^{\mathsf T}}\otimes I$.
The operators $B^{-1}H_{a|j}B^{-1}$ form a measurement on the
support of $B$, with the inverse taken there. Extend the measurement
arbitrarily on the kernel. Preparing $B\sum_k|k,k\rangle$ and
applying $T$ to the second factor gives $B C_T B$, so this quantum
experiment reproduces every branch probability. This is the
one-use tester construction of \cite{ziman}. Conversely, an ordinary
quantum test with a reference of input dimension can be performed
in closure by visible preparation and readout on $2b$ sites.
On this subspace the implementations agree, since $R_{2b,b}$ fixes $o_{2b}$. Extra idle sites may be padded and discarded.
Since the flag is classical, its measurement can always be taken
diagonal in the flag basis. The channel discrimination formula with an input-sized reference \cite{watrous,ancilla} gives \eqref{eq:within}.

\emph{A fixed number of idle sites.}
Let $n=b+s$ and forget the public label. Whatever the instrument $T$, determinism and interchange give
\begin{equation}\label{eq:forget}
 J(C_\tau)\overline T=J(C_\tau).
\end{equation}
Indeed $J(C_\tau)$ discards the active output and inserts the product preparation $\tau$. Discard after $\overline T$ preserves the entire idle marginal, even if an individual outcome would change it. Thus for $T\in\mathcal O$,
\[
 K_R(C_\tau)\overline T
 =K_R(C_\tau)P_b\overline T=J(C_\tau)\overline T=J(C_\tau),
\]
using \eqref{eq:intertwine}. Also, $K_R(C_\tau)\overline{K_R(\Phi)}=K_R(C_\tau)K_R(\id_b)$, since the forgotten visible instrument is trace preserving and the record map is common. This last channel acts by $C_\tau$ on the active matrices and $R_{n,b}^2$ on records. These computations give a common lower bound independent of both instruments,
\[
 d_s(K_R(\Phi),T)\ \ge\
 d_s\big(K_R(C_\tau)K_R(\id_b),J(C_\tau)\big).
\]
For an upper bound use the matched choice in \eqref{eq:intertwine} and contractivity under a common physical readout, giving
\[
             d_s(K_R(\Phi),J(\Phi))\le D_{b,s}.
\]

If $S_n=V_n$, then $P_b^{[s]}=I$, proving one implication of \eqref{eq:forwardgap}. Otherwise choose $k\le n$ minimal with $S_k\ne V_k$. Place two distinct states of the kind in Corollary~\ref{cor:one} on $k$ sites containing at least one active site, with the same pure elementary marginals. Pad by independent copies of this ray. The two padded inputs are distinct by discard, and their difference has the form $q\otimes(h-h')$ with $h\ne h'$ by Lemma~\ref{lem:fibre}. Projecting the chosen active site kills this difference, first at width $k$ by product spanning on the other $k-1$ sites, then on the padded inputs by independence. Thus $J(C_\tau)$ gives the same output on the two inputs. The other channel keeps their outputs distinct, since $R_{n,b}^2$ is nonsingular and the visible output has trace one. The channels differ on at least one of the two inputs and separation gives a strictly positive lower bound independent of $\Phi,T$. This proves \eqref{eq:forwardgap}, including the trivial single-wire case.

\emph{The lower endpoint for unchanged records.}
Take $R=I$. The same argument gives the distance of $K(C_\tau)$ and $J(C_\tau)$ as a lower bound. This distance equals $Q_{b,s}$. The map $K(C_\tau)$ commutes with $P_b$ by Lemma~\ref{lem:fibre}, since $P_b$ is a product of one-site projections acting only on records. It sends every input into the restricted family defining $Q_{b,s}$ and fixes that family. To see the latter assertion apply the attenuation argument of Lemma~\ref{lem:fibre} just at the active sites, leaving all idle coordinates free. Hence $K(C_\tau)$ and $J(C_\tau)=P_b K(C_\tau)$ test precisely the through wire and the projection on that family. The upper bound in \eqref{eq:finite} is the preceding matched bound with $R=I$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  op/.style={draw=blue!45!black,fill=blue!4,minimum height=7mm,
     minimum width=2.45cm,inner sep=2pt},
  side/.style={font=\footnotesize}]
  \foreach \y/\l/\r in {0/{active $A$}/{output $A$},-1.12/{blanks $B$}/{discard},-2.04/{reference $F$}/{reference $F$}}{
    \draw[->,semithick] (0,\y) -- (9.15,\y);
    \node[anchor=east,side] at (-.05,\y){\l};
    \node[anchor=west,side] at (9.2,\y){\r};
  }
  \foreach \x in {1,8.15}{
    \draw[blue!45!black,thick] (\x,0) -- (\x,-1.12);
    \foreach \y in {0,-1.12}{
      \draw[blue!45!black,thick] (\x-.105,\y-.105) -- (\x+.105,\y+.105)
          (\x-.105,\y+.105) -- (\x+.105,\y-.105);
    }
    \node[side,above] at (\x,.19) {$K(\mathrm{SWAP})$};
  }
  \node[op,fill=black!5,draw=black!70] at (3.12,0) {$K(\Phi)$ or $T$};
  \node[op] at (6.03,0) {$K(\tau\Tr)$};
  \node[side,above] at (4.57,-1.08) {stored visible input};
  \node[side,above] at (4.57,-2.02) {idle throughout};
\end{tikzpicture}
\caption{A test independent of the unknown instrument. The two exchanges move only visible matrices. The instrument acts on the blank state $\tau$ and its label is ignored. The resulting action on $AF$ is the through wire for $K(\Phi)$ and the projection for any $T\in\mathcal O$.}\label{fig:restore}
\end{figure}

\emph{Recovering the unrestricted comparison.}
Given any input $z$ for $D_{b,s}$, append $b$ independent blanks in $\tau$ and use $K$ of the visible swap between the two lists, as in Figure~\ref{fig:restore}. The active marginal becomes $\tau$, so the resulting input is allowed for $Q_{b,s+b}$. The swap commutes with the projection on the original list because it acts only on visible factors. That projection in turn commutes with appending independent blanks, by parallel composition. Thus applying the inverse visible swap and discarding the blanks after the test recovers $z$ or $P_b^{[s]}z$. This proves $D_{b,s}\le Q_{b,s+b}$.

It follows that $\sup_s Q_{b,s}=D_b$. For every fixed $T\in\mathcal O$ the lower bound after taking this supremum is $D_b$ and the matched choice attains it. This proves \eqref{eq:across} without interchanging an infimum and a supremum.

\emph{Independent repetitions.}
This part needs only Theorem~\ref{thm:projection}. The $b$ individual projections compose to $P_b$. Replacing them
one at a time bounds the change of any test by $bD_1$.
Repeat a one-site test with probabilities $p,q$ on $b$ independent
copies, each with its own reference. The two laws are products
because the projections act on the respective copies. Reading just
one result gives $|p-q|$. The best event on all results gives their
total variation distance. For probability laws $r,t$ put
$F(r,t)=\sum_x\sqrt{r_x t_x}$ and
$d_{\rm TV}(r,t)=\tfrac12\sum_x|r_x-t_x|$. Then
\[
 1-F(r,t)\le d_{\rm TV}(r,t)\le\sqrt{1-F(r,t)^2}.
\]
The first bound follows by comparing the minimum with the geometric
mean, and the second by Cauchy--Schwarz applied to the difference
and sum of the square roots. Since $F$ multiplies under products,
the repeated test gives at least $1-(1-|p-q|^2)^{b/2}$.
Taking the supremum proves \eqref{eq:amplify}. By separation,
$D_1=0$ exactly when the one-site projection is the identity on
every extension. Its image is the independent span across that
cut. Induction on width gives the equivalence with local tomography.
\end{proof}

Thus for any fixed $b\ge1$ even a single prescribed instrument can be used for the qualitative test. Under $\mathsf F_\infty$, equality of its $K_R$ implementation with some member of $\mathcal O$ on all references forces local tomography by \eqref{eq:forwardgap}. The converse for the matched instrument follows from \eqref{eq:intertwine}. A constant channel suffices. The precise value in \eqref{eq:across} uses the stronger availability of $K$.

\begin{corollary}[Approximate output invariance]\label{cor:budget}
Under the assumptions of Theorem~\ref{thm:distance}(3), fix the labels and take any $\epsilon\ge0$. Write $P_bT$ for branchwise postcomposition. Among all instruments in normalized closure,
\begin{equation}\label{eq:budget}
 \inf_{T:\,d_{\rm obs}(T,P_bT)\le\epsilon}d_{\rm obs}(K(\Phi),T)
   =(D_b-\epsilon)_+ ,
 \qquad x_+=\max\{0,x\}.
\end{equation}
The same value holds with the weaker constraint $d_{\rm obs}(\overline T,P_b\overline T)\le\epsilon$. For a fixed $s$ and the one-outcome constant target the corresponding formula is
\begin{equation}\label{eq:budgetlocal}
 \inf_{T:\,d_s(T,P_bT)\le\epsilon}d_s(K(C_\tau),T)=(Q_{b,s}-\epsilon)_+ .
\end{equation}
\end{corollary}
\begin{proof}
Forgetting the label cannot increase distance. Apply \eqref{eq:across} to the one-outcome target $K(\overline\Phi)$ and the competitor $P_b\overline T$, which belongs to $\mathcal O$ by idempotence. Then
\[
 D_b\le d_{\rm obs}(K(\overline\Phi),\overline T)
            +d_{\rm obs}(\overline T,P_b\overline T)
 \le d_{\rm obs}(K(\Phi),T)+\epsilon
\]
under either constraint. For sharpness, $P_b$ acts only on records by Lemma~\ref{lem:fibre} and the sitewise construction of $P_b$. Thus $P_bK(\Phi)=K(\Phi)P_b=J(\Phi)$ branchwise. For $T_t=(1-t)J(\Phi)+tK(\Phi)$, $0\le t\le1$, we obtain
\[
 d_{\rm obs}(T_t,P_bT_t)=tD_b,\qquad
 d_{\rm obs}(K(\Phi),T_t)=(1-t)D_b .
\]
Choose $t=\min\{1,\epsilon/D_b\}$ when $D_b>0$ and zero otherwise. For \eqref{eq:budgetlocal} use \eqref{eq:finite} and the matched constant pair, substituting $Q_{b,s}$ for $D_b$ throughout.
\end{proof}

The constraint compares the device with itself followed by a specified projection. Both distances in \eqref{eq:budgetlocal} use the same reference size. Section~\ref{sec:examples} gives an example where imposing the unrestricted constraint changes the fixed-size optimum.

\section{What a finite reference can miss}\label{sec:examples}
The two inequalities at the ends of \eqref{eq:finite} concern different limitations. In the first example projecting the input is easier to detect than replacing a carrier during a reset. In the second the optimal advantage for one active site can require arbitrarily many idle sites.

\subsection{A quantum degree of freedom on a pair}
Use the latent composition of \cite[Section~II]{erba} and \cite[Proposition~25]{qr11} with the following choice of edge state and devices. Give each wire a visible $d$-level system. Each unordered pair carries an extra $r$-level system, with $r=d^2$. Allow every density matrix on the tensor product of all vertex and edge spaces. Independent preparation inserts $\omega=I_r/r$ on each edge crossing the cut. Discard traces out the removed vertices and all incident edges. Permuting wires relabels all factors.

Allow all instruments on a fixed list acting on its vertices and internal edges with identity on the rest, as well as preparations, routing and discard. These rules are consistent. Every crossing edge is independently initialized once, and an operation on a disjoint list cannot inspect or alter it. A discarded edge is traced out once in either order. For fixed input and output lists a surviving input wire follows a partial injection into the outputs. Its edges to idle sites are carried along unchanged, or are lost when that wire is discarded. A new output has independent crossing edges. These finitely many patterns together with internal quantum maps give finite process span. The visible partial swap of Section~\ref{sec:sharp} is reversible at all widths, has the required slopes and leaves every edge alone. Visible congruences leaving the edges fixed are available after scaling. By uniqueness of the homomorphic $\mathrm{SL}_d(\C)$ lifts in Appendix~\ref{app:filters}, these are the visible coordinates used by $K$.

Take one active wire and one idle wire. The projection $P_1^{[1]}$ replaces their joint edge by $\omega$, keeping the joint visible marginal. The optimal advantage is
\begin{equation}\label{eq:edge}
        D_{1,1}=1-d^{-4},\qquad
        d_1(K(C_\tau),J(C_\tau))=Q_{1,1}=1-d^{-3}.
\end{equation}
In particular the matched upper bound by $D_{b,s}$ in \eqref{eq:finite} can be strict.

The trace-distance calculation is a special case of depolarizing-channel discrimination. In \cite[Theorem~1(i), Eq.~(25)]{manna}, take the identity and completely depolarizing endpoints, channel dimension $r$ and $k$ equal nonzero Schmidt weights. The positive root is $1-1/(kr)$. We give a direct bound to make the reference restriction explicit. Let $m$ be the dimension of the visible space available to correlate with the edge, and put $k=\min(m,r)$. For a pure state $|\psi\rangle$ with visible marginal $\rho$,
\[
      |\psi\rangle\langle\psi|\ \le\ k\,\rho\otimes I_r .
\]
Indeed $(\rho^{-1/2}\otimes I_r)|\psi\rangle$ has squared norm equal to the Schmidt rank, using the inverse on the support. Thus $\rho\otimes\omega$ dominates the input projector divided by $kr$, bounding their half trace distance by $1-1/(kr)$. Convexity gives the same bound for mixed states. A maximally entangled state of rank $k$, tested against itself, attains it. For $D_{1,1}$ the full visible pair has $m=d^2$. A pure active marginal forces a product with that vertex, leaving $m=d$. This proves \eqref{eq:edge}. For $d=2$ the two values are $15/16$ and $7/8$. This excludes a general zero-overhead recovery. It does not establish optimality of the overhead $b$ for larger lists.

\paragraph{Why the output condition matters.}
In a variant of this model change only the independent edge state to a pure state. For $b=2,s=0$, an orthogonal edge input gives $D_{2,0}=1$. Consider a channel $T$ that first applies $P_2$ and then replaces the internal edge by $I_r/r$, leaving the visible pair alone. This channel satisfies $T=TP_2$ with every reference. Yet
\[
 d_0(K(\id_2),T)=1-r^{-2}<1
\]
by the calculation with $m=d^2=r$. In comparison, any channel satisfying $P_2T=T$ has the prescribed pure output edge and is at distance one from the through wire at this width. Thus exchanging the input and output conditions can change even the fixed-width optimum. This comparison makes no claim about their unrestricted infima.

\subsection{Noisy readout of relative bits}
Use the sign model of \cite[Theorems~69.76 and~69.86]{unified}. We adapt the noise sampling and majority argument there from communication scores to single-use distances. On $n$ sites states are positive matrix lists $(z_x)_{x\in\{0,1\}^n}$ with $z_x=z_{\bar x}$ for bitwise complementation and $\sum_x\Tr z_x=1$. Use independent products, routing, discard, all invariant preparations and individual bit flips. Visible instruments on a fixed list act identically for every bit string and leave the bits in place. A destructive measurement first flips each consumed bit independently with probability $\delta$, $0\le\delta<1/2$. It then uses any visible measurement depending on the noisy string with each reported effect invariant under global complementation. Close these operations under circuits. For fixed types each circuit acts by a complement-covariant linear map on the full spaces of matrix lists before imposing the symmetry, tensored with the identity on spectators. This gives finite process span. Invertibility of the noise matrix on invariant lists gives separation, since without noise the invariant rows span the dual. The visible partial swap gives the calibration calculated in Section~\ref{sec:sharp}. As in the edge model, visible congruences after scaling realize the homomorphic lifts, so $K$ acts on visible matrices with the relative bits unchanged. Two sites already admit different relative bits at the same visible input.

Let $w_m=\operatorname{Bern}(\delta)^{\otimes m}$, let $\bar w_m$ be its bitwise complement law, put $\mu_m=(w_m+\bar w_m)/2$ and let $u_m$ denote the uniform law on strings. At length zero use the one-point law. Then
\begin{align}
 D_{b,s}&=d_{\rm TV}(\mu_{b+s},u_b\otimes\mu_s),\label{eq:bits}\\
 D_{1,s}&=(1/2-\delta)\,d_{\rm TV}(w_s,\bar w_s),\qquad
 D_b=d_{\rm TV}(w_b,u_b).\label{eq:bitsfull}
\end{align}
Indeed $P_b$ replaces the active bits by independent fair bits, leaving the visible matrices and the idle marginal unchanged. Sample the destructive noise once at the start for every incoming bit. Until consumption the noise follows the bit through routing and commutes with any classically controlled flip. No bit can be consumed twice. Even an adaptive final test therefore factors through initial noise on the incoming string and subsequent processing of that noisy string and the visible matrices.

Condition on a complementary pair of initial strings. The two strings have identical conditional visible state and equal weight. Up to a fixed bitwise translation the two noisy laws are those in \eqref{eq:bits}. Averaging over pairs gives the upper bound. Conversely choose all initial bits equal to one fair bit and apply a likelihood test to the noisy string. Both laws are invariant under global complementation, so the optimal event is allowed. The one-site formula follows by splitting on the first noisy bit. For general $b$ convexity gives the upper bound $d_{\rm TV}(w_b,u_b)$ by conditioning on the common bit. Estimating that bit by a majority on an odd number of idle sites achieves this value in the limit. For $0<\delta<1/2$ the two idle laws have overlapping support at every finite $s$, so $D_{1,s}<D_1$.

At $\delta=0$ we have $D_b=1-2^{-b}$. More generally $D_1=1/2-\delta$ can be arbitrarily small. The squared affinity of the single-bit laws $w_1,u_1$ is $(1+\sqrt{1-4D_1^2})/2\ge1-2D_1^2$. Thus $D_b\le\sqrt{2b}\,D_1$ in this family. Together with \eqref{eq:amplify}, this shows that the worst-case number of active sites needed to reach any fixed advantage strictly between zero and one is of order $D_1^{-2}$ as $D_1$ tends to zero. The number of idle sites is unrestricted in this statement.

\paragraph{Different reference sizes in the constraint and the objective.}
Take $b=1$, $0<\delta<1/2$ and $s\ge1$. The equal-bit witness works with fixed product visible blanks, so $Q_{1,s}=D_{1,s}$. For one-outcome channels $T$ in normalized closure and $\epsilon\ge0$, we have
\begin{equation}\label{eq:mixed}
 \inf_{T:\,d_{\rm obs}(T,P_1T)\le\epsilon}
       d_s(K(C_\tau),T)=D_{1,s}(1-\epsilon/D_1)_+ .
\end{equation}
To see this, fix the active visible blank and ignore the output matrices. A one-site circuit induces a binary stochastic matrix on the active bit commuting with complementation. This follows from the full-list extension of each primitive above and invariance of private preparations. The stochastic matrix is a mixture of identity and flip with probabilities $(1+\lambda)/2,(1-\lambda)/2$. For a limit, take a convergent subsequence of these matrices along a diagonal approximation on all finite widths. On the equal-bit witness, flipping the active bit interchanges the two choices of relative sign. Their midpoint is the projected law. Hence after noise the output law is the projected law plus $\lambda$ times the difference between the through and projected laws. The same invariant likelihood test gives
\[
 d_{\rm obs}(T,P_1T)\ge|\lambda|D_1,\qquad
 d_s(K(C_\tau),T)\ge |1-\lambda|D_{1,s}.
\]
This proves the lower bound. The mixtures in Corollary~\ref{cor:budget} attain it. Since $D_{1,s}<D_1$, \eqref{eq:mixed} is strictly larger than \eqref{eq:budgetlocal} for $0<\epsilon<D_1$.

\section{Why one additional reversible site matters}\label{sec:sharp}

The examples in \cite[Theorem~69.35 and Propositions~69.63 and~69.94]{unified}
use matchings to delay the first extra record, to limit the size of
independent signals, and to limit communication with short-lived marks.
Here we erase an edge of prescribed size only when it meets exactly
one contact port. This keeps the contact reversible through the very
width at which a local measurement can fail to preserve the record.

\begin{proposition}[A width obstruction for one active site]\label{prop:sharp}
For every $d,N\ge 2$ and $c>0$ there is a theory satisfying the
contact assumptions with $V=\Herm_d(\C)$ and first excess at $N$.
All placements through $N$ sites act by base automorphisms.
On $N$ sites with $N-1$ idle, set
\[
             \eta_c=\frac{2c}{\sqrt{c^2+4}+c}.
\]
Every one-site channel has error at least $\eta_c$ relative to
the target $X\mapsto\alpha\Tr X$ for any pure $\alpha$, acting
with identity on $M_N$. For the L\"uders instrument $X\mapsto p_j Xp_j$ of any rank-one basis measurement with identity on $M_N$, every one-site instrument with the same labels has error at least
$(1-1/d)\eta_c$, even after forgetting the outcome.
Here error is the supremum of absolute differences in binary
probabilities over normalized inputs and final tests on the $N$ sites.
Both bounds hold in normalized closure.
\end{proposition}

\begin{proof}
\emph{States and devices.}
A matching $M$ is a collection of disjoint $N$-element subsets
of the sites, called edges. Write $M|_F$ for its edges contained
in $F$. A state on $n$ sites consists of positive matrices $z_M$
on $(\C^d)^{\otimes n}$ with $\sum_M\Tr z_M=1$.
Independent products take tensor products and unions of matchings.
Discard traces out the lost sites and restricts the matching,
adding blocks with the same remaining label. Below $N$ only the
empty label occurs. At $N$ there are two labels, vacant and occupied. In this model the visible endomorphisms in \eqref{eq:copies} act identically in every block. To check this without choosing a lift, insert any fixed label with an arbitrary product of pure projectors. In the coordinates of Lemma~\ref{lem:fibre}, contracting this linear insertion by any record row gives an endomorphism with all product projectors as eigenvectors. Connectedness and spanning make it scalar. Thus changing from the block coordinates to \eqref{eq:copies} changes only the record basis.

Allow all preparations and routing of wires with their labels.
A device consuming a list $F$ may use any quantum instrument on
its visible matrices depending on $M|_F$. It supplies fresh outputs
with a matching of its choice, possibly correlated with the outcome,
and retains $M|_{F^c}$ on the other sites. Each old edge meeting $F$ is deleted in full. New edges use only fresh outputs. These devices include
all destructive measurements by blockwise quantum effects, so states
are separated and total trace is the unique deterministic effect.

The remaining primitive is the contact on sites $i,j$. Conjugate
the visible pair by $\exp(-itS)$, where $S$ is the Hilbert space
swap. Independently delete each edge $E$ with
$|E\cap\{i,j\}|=1$ with probability $1-e^{-ct}$. The deletions
are unobserved. Generate the allowed circuits by composition,
randomization, classical control and coarse-graining.

\emph{Consistency and calibration.}
The survival probabilities multiply in time, giving continuous
forward semigroups. Disjoint contacts commute even when both can
delete the same edge. A deletion leaves the internal matching of
any disjoint device unchanged. An edge touching a consumed site
is lost in either order, and a fresh edge there misses both contact
ports. Thus disjoint operations commute. The rules respect relabelling,
independent insertion and discard of spectators. For fixed input and output lists the process span is finite even over all spectators.
Indeed, on a refined branch the surviving input wires give a partial
injection into the outputs. Each edge crossing to a spectator can
only follow this injection or disappear. Its fate depends on its
subset of input ports and the branch, with finitely many such
subsets. The internal labels and the visible linear maps therefore
require only finitely many coefficients.

Through width $N$ a present edge contains both contact ports.
Each block undergoes a unitary conjugation, also for $N=2$.
At width $N+1$ an edge can meet just one port. Its output
probability is then at most $e^{-ct}$, so the base map fails
to be onto for $t>0$.
On independent pair inputs only the vacant block occurs.
Both marginal slopes are $X\mapsto-i[p,X]$ for a setting $p$.
They vary and act irreducibly on traceless Hermitians since the
settings span $\Herm_d(\C)$ and $\mathfrak{su}(d)$ is simple.
The product table represents unitary conjugation in fixed input
and output bases. Its relative determinant has modulus one,
giving zero logarithmic curvature.

\emph{Tracking the original site.}
Start in the occupied block with a visible product input whose
first site is a pure state $\beta$. Put $P=I-\beta$ on that site.
A local circuit may use arbitrary private preparations and route
the original wire to any port. The other $N-1$ sites stay idle.
No private device can create an edge meeting them. Consequently
the output can be occupied only if the original wire reaches the
output with its edge intact. Every contact touching that wire
while the edge survives meets exactly one of its endpoints.

On each surviving branch write $\rho$ for the unnormalized visible
state including private systems, $w=\Tr\rho$ and $q=\Tr(P\rho)$,
following $P$ under routing. During a contact touching the wire,
\[
 \dot w=-cw,\qquad
 \dot q=\Tr(i[S,P]\rho)-cq
 \le 2\sqrt{q(w-q)}-cq\le a w,\qquad
 a=\frac{\sqrt{c^2+4}-c}{2}.
\]
The first bound follows by Cauchy--Schwarz on the two off-diagonal
blocks for $P$ and $\|S\|=1$. The second uses the largest eigenvalue
of $\left(\begin{smallmatrix}-c&1\\1&0\end{smallmatrix}\right)$.
Private operations preserve both quantities after summing their
branches. Consumption or loss of the tracked wire removes its
contribution. Since $q$ starts at zero, integration and summation
over the adaptive tree give
\[
                q_{\rm out}\le (a/c)(1-p),
\]
where $p$ is the final occupied probability and $q_{\rm out}$ tests
occupation together with $P$. Indeed the total mass lost at contacts
is at most $1-p$.

Both tests are physical. If the ideal probabilities are $1,q_*$
and the error is $\varepsilon$, then
$q_*-\varepsilon\le q_{\rm out}\le (a/c)\varepsilon$.
Since $a^2+ca=1$ and $c/(c+a)=\eta_c$, we have $\varepsilon\ge\eta_c q_*$. Choose $\beta$ orthogonal to
the reset target for $q_*=1$, or an equal superposition in the
measurement basis for $q_*=1-1/d$. Continuity gives the same
inequalities in normalized closure.
\end{proof}
\section{Scope of the conclusions}
The partial-swap examples have the same isolated response table as ordinary quantum theory. Their extra records can change single-use discrimination, the reference size needed to approach its optimum, and the feasibility of preserving pre-existing correlations during a measurement. To identify them experimentally one must specify the carrier passed to the next laboratory. For the particular lifts constructed here, a comparison after a probability-one outcome detects a failure of local tomography on suitable inputs, and the quantitative comparison applies to every same-width instrument under reversible placements. Finding those inputs with a restricted preparation set is a separate question.

The construction gives limits at fixed experimental widths. It does not bound the cost of achieving a specified accuracy with actual contacts. Moreover the real tensor factor $M_n$ describes the action of local filters. Neither a tensor-product order on the entire state cone nor an independent physical system with state space $M_n$ follows from this representation. The finite-reference inequalities leave open which smaller reference costs can be certified for specified families of instruments.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples, literature searches, verification code, drafting and \LaTeX{} preparation.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\appendix
\section{Local matrix copies at a finite cutoff}\label{app:filters}

We prove the finite-cutoff assertion of Lemma~\ref{lem:copies}.
For data registers of widths $1\le n\le N$ the proof uses forward
placements through width $N+1$. We give the details of the extension
in \cite{unified} of the pair argument in \cite[Sections~5--7]{qr11}.
A compactness argument gives uniqueness of the continuous group homomorphisms lifting the special linear action and allows us to work in a fixed two-dimensional subspace of the probe wire for every $d$.

\paragraph{Simultaneous generators.}
Use the isolated matrix coordinates of \cite[Theorems~1 and~8]{qr11}.
Let $P$ be the linear projection onto the isolated component of $\prod_{n=1}^N\operatorname{End}_{\R}(V_n)$.
Discarding all spectators first computes the output mass from
the isolated action and the input marginal. Thus bounded isolated
mass rows bound the entire tuple, by positivity and a spanning set
in each compact normalized base. The group $G$ of invertible tuples
in $\mathcal Q_N$ with inverse in $\mathcal Q_N$ is closed relative
to the product of general linear groups. Put
\[
 \mathfrak w=\{Y\mid e^{tY}\in\mathcal Q_N\text{ for all }t\ge0\},
 \qquad
 \mathfrak a=\mathfrak w\cap(-\mathfrak w)=\operatorname{Lie}(G).
\]
The product formula makes $\mathfrak w$ a closed convex cone,
invariant under conjugation by $G$. If $Y\in\mathfrak w$ is nilpotent
and $PY=0$, then $e^{tY}$ is a bounded polynomial for $t\ge0$,
so $Y=0$.

Supply a probe $xx^*$ and test with $(y+\epsilon x)(y+\epsilon x)^*$
for orthonormal $x,y$ and real $\epsilon$. Positive rows are limits
of rescaled outcomes by \cite[Lemma~4]{qr11}. Their contractions
on each register are continuous in the row, as one sees by testing
the remaining register first. With contact time $t$ the resulting
tuple is
\[
 \epsilon^2\id+tB(\epsilon)+O(t^2).
\]
Each component is right analytic by the finite-dimensional semigroup
law. At $\epsilon=0$ the isolated derivative vanishes by positivity
for both signs of time on the isolated pair. The mass estimate gives
$O(t^2)$ on all registers, hence $B(0)=0$. Euler products give
$B(\epsilon)/\epsilon^2\in\mathfrak w$ for $\epsilon\ne0$.
Multiplying by $|\epsilon|$ and taking opposite limits gives
$B'(0)\in\mathfrak a$.

Write $\rho(X)v=Xv+vX^*$. The slice calculation of
\cite[Section~5.3]{qr11} uses only the isolated slices $PB'(0)$ and gives a nonzero
space
\[
 \mathcal H=\{H\in\Herm_d(\C)\mid \Tr H=0,\quad
          \rho(H),\rho(iH)\in P\mathfrak a\}.
\]
Indeed the cross terms separate the probe generators modulo scalars,
so a nonzero interaction supplies both generators for a traceless
Hermitian factor. Each marginal slope $\rho(iR)$ has a forward lift
$Y\in\mathfrak w$ by Euler products with fresh settings.

For clarity, the transport argument there works on the whole tuple.
For $H\in\mathcal H$ take lifts $J_1,J_2\in\mathfrak a$ of
$\rho(H),\rho(iH)$. Average $J_1$ by conjugation under the compact closure of
$e^{\R J_2}$, which preserves mass in both directions. The lifts
now commute. In $e^{s\operatorname{ad}J_1}Y$ isolate the largest
positive real part $\lambda$, if present, by dividing by
$e^{\lambda s}s^b$ for its largest polynomial degree $b$ and taking
$s\to\infty$ along a sequence returning all phases to one by torus recurrence.
The nonzero limit $Z\in\mathfrak w$ belongs to the real-part
$\lambda$ space. Every element there is nilpotent since conjugation
by $e^{-sJ_1}$ sends it to zero. Thus $PZ\ne0$, forcing $b=0$
by diagonalizability of $\operatorname{ad}\rho(H)$. Hence $Z$ is
the whole component and $PZ=\rho(X_\lambda)$ with
$[H,X_\lambda]=\lambda X_\lambda$.
Conjugating $Z$ by $e^{\pi J_2/\lambda}$ reverses its projection
within the same space. Their sum vanishes by the nilpotence test,
so $Z\in\mathfrak a$. Half the angle also supplies
$\rho(iX_\lambda)\in P\mathfrak a$. Subtract $Z$ and repeat,
using $-H$ for negative real parts. Summing the components with
coefficients $-\lambda$ gives $[iR,H]\in\mathcal H$.
Irreducibility gives every traceless Hermitian $H$. A Levi factor
in the inverse image of $\rho(\mathfrak{sl}_d(\C)_{\R})$ has a simple
summand mapping isomorphically onto this algebra. Integration from
the simply connected group gives a lift $\sigma$ of
$g\mapsto\Ad_g$ from $\mathrm{SL}_d(\C)$ into $G$.

\paragraph{Uniqueness and restriction.}
The set $D=\{T\in\mathcal Q_N\mid PT=\id\}$ is compact by the
mass estimate. Conjugation by $\sigma$ preserves $D$ and is therefore
uniformly bounded on $\lin D$. This action is trivial. Indeed each
elementary unipotent is conjugate by diagonal matrices to elements
tending to identity. Uniform bounds on the conjugators and their
inverses force its action to be identity, and these elements generate
the group. Thus $\sigma$ centralizes $D$. For any other continuous
homomorphic lift $\tau$
the quotient $\tau(g)\sigma(g)^{-1}$ is consequently a homomorphism
with bounded image in $D$, trivial by the same argument.
Restriction to a smaller cutoff therefore gives its unique lift.
This uniqueness concerns a group homomorphism into $G$. An isolated channel alone does not determine an event on all extensions, as the through wire and $P_1$ illustrate.

\paragraph{A probe with variable overlap.}
Take $N\ge2$. The pair restrictions are the lifts of
\cite[Theorem~8]{qr11}. We use the short word at the start of the
proof of \cite[Theorem~9]{qr11}. Conjugating the contact by local
special unitaries permits any prescribed interaction
$H_{\rm int}$ with zero partial traces to first order, up to local
terms. This uses positive times since the orbit of the original
interaction spans the interaction space and has mean zero.
For clarity, let $W(t)=\exp(c_m tJ_m)\cdots\exp(c_1 tJ_1)$ be this word, where $c_j\ge0$ and $J_j$ are locally conjugated generators on the isolated pair. The orbit spans and has mean zero, so its convex hull contains zero in its relative interior. A supporting functional through zero would otherwise be nonnegative with zero mean on the orbit, contradicting spanning.

Write $J=\sum_j c_jJ_j$. The positive semidefinite quadratic form in \cite[equation~(19)]{qr11} vanishes on every $J_j$ because the conjugations preserve the independent space and the kernel of product readout. Its null space is linear, so it vanishes on $J$. Moreover
\[
      W''(0)-J^2=\sum_{k>j}c_kc_j[J_k,J_j].
\]
Each bracket belongs to the Lie algebra of isolated base automorphisms. Its compressed pairing at a product probability zero is the derivative of a two-sided nonnegative function at a zero, hence vanishes. The comparison in \cite[equation~(20) and proof of Theorem~9]{qr11} applied to $\exp(tJ)$ therefore gives the required second-order pairing also for $W(t)$ and its comparison Hamiltonian $H_*$. Equality of first derivatives as maps allows smoothly moving tests. The possible transpose is absorbed
into the probe preparation and test.

Approximate each fixed control and its inverse simultaneously through $N$. Extend this finite list to width $N+1$ along a common convergent subsequence, using the mass estimate.
Choose these extensions before varying any probe parameters.
They need not be inverse on the larger register. At time zero
they cancel on every data input with an independent probe by the
product identities at widths through $N$. More explicitly, a lifted control on data and probe restricts on the inserted span to
$\widetilde g\,\iota=\iota(g_{\rm old}\otimes g_{\rm probe})$,
where the factors denote their actions on the data register and isolated probe. This identity holds on independent inputs before taking limits and extends by linearity. The analogous formula for the inverse controls gives $\widetilde W(0)\iota=\iota$. Supply $rr^*$ and test
with $l_t^*l_t$, where $l_t=j+ta w$, $jr=0$, $wr=1$ and $a\in\C$.
The comparison amplitude has leading term $tM$ with
\[
 M=aI-i(I\otimes j)H_*(I\otimes r).
\]
The isolated branch is $t^2\Ad_M+O(t^3)$ by the product-zero
comparison. The mass estimate and analyticity give a tuple
$t^2F+O(t^3)$ with $F\in\mathcal Q_N$ and $PF=\Ad_M$.
At each width each real matrix entry of $F$ has the form
\[
 bFx=jU_2(rr^*)j^*+2\operatorname{Re}\bigl(\bar a jU_1(rr^*)w^*\bigr)
       +|a|^2 b(x),
\]
where $x,b$ are the input and output row and $U_k$ are the probe
Taylor coefficients after testing with $b$, real linear in $rr^*$. Here $U_0(rr^*)=b(x)rr^*$
by cancellation. For every $j'$ annihilating $r$ the same estimate
gives $j'U_1(rr^*)j'^*=0$. Polarization yields $jU_1(rr^*)=c r^*$.

\paragraph{The possible modules.}
Complexify $V_n$ at the active site. As in
\cite[Theorem~10]{qr11}, the simple constituents are polynomial
types in $g,\bar g$ with both partitions ending in zero
\cite{knapp,fh}. Here the complexified Lie algebra is the sum of two
copies of $\mathfrak{sl}_d(\C)$ with real form $X\mapsto(X,\bar X)$.
The total degree $k$ is at most two. Indeed
$\operatorname{diag}(e^s,\ldots,e^s,e^{-(d-1)s})$ acts on a highest
vector by $e^{ks}$, while the mass estimate bounds the lift by
$O(e^{2s})$ for $s\ge0$.

For invertible $M$ choose $\eta^d=\det M$. Then
\[
 F=|\eta|^2\sigma(M/\eta)T,\qquad T\in D.
\]
Indeed multiplication by $|\eta|^{-2}\sigma(M/\eta)^{-1}$
preserves the cone of tuples and gives isolated action $\id$.
There is no assumption about the action of the center.
Since $T$ commutes with the lift it acts only on multiplicities
in each isotypic component. For bounded $M$ the restriction of $F$ there
is $O(|\eta|^{2-k})$ by polynomiality and compactness of $D$.
Thus for $k<2$ the restriction vanishes whenever $M$ becomes
singular, by continuity in $a$.

Embed the Pauli matrices $X,Z$ by zero outside two coordinates
at each port and choose $H_{\rm int}=X\otimes X+\delta Z\otimes Z$,
$0<\delta<1$. Use $r=(1,z)^T$, $j=(-z,1)$, $w=(1,0)$ on those
coordinates. Absorb the local scalar into $\alpha=a+h(z)$, with
$\deg h\le2$. Then
\[
 M=\alpha I-i(1-z^2)X+2i\delta z Z.
\]
The entries $c,\bar z c$ above have bidegree at most $(2,1)$
in $z,\bar z$, so $c$ is holomorphic of degree at most two.
Consequently $F$ is a linear combination of $f_i\bar f_j$ for
$f=(1,z,z^2,\alpha)$, with coefficient $\id$ at $|\alpha|^2$.
Take a holomorphic branch of
$\alpha^2=-(1-z^2)^2-4\delta^2z^2$ on a disk avoiding its zeros.
The two-dimensional block is singular and the remaining block, if present, is $\alpha I$, so $M$ is singular. The four functions are linearly independent. Otherwise $\alpha$ would be polynomial on the disk and the radicand a polynomial square, contrary to its four simple roots for $0<\delta<1$. Write $f(z)=\sum_{k\ge0}v_k(z-z_0)^k$ at the disk center. The $v_k$ span $\C^4$, since any row killing them annihilates the functions. A vanishing form $f^*Af$ gives $v_k^*Av_l=0$ for all $k,l$ by mixed derivatives, hence $A=0$. Thus all $f_i\bar f_j$ are independent. Vanishing on a type of degree
below two contradicts the identity coefficient.

Finally choose an interaction giving
$M=aI+\operatorname{diag}(b_1,\ldots,b_d)$ with distinct real $b_i$
of sum zero, shifting $a$ by a constant. This uses the indicated
diagonal matrix tensored with the Pauli $Y$ and probe vectors
$r=e_1$, $j=e_2^*$, $w=e_1^*$. On a symmetric or exterior square
and for invertible $M$, the diagonal
blocks of $F$ in the tensor basis are
$(a+b_i)(a+b_j)B$ with the same multiplicity matrix $B$ for all
allowed pairs, absorbing the common scalar $|\eta|^2/\eta^2$ in $B$.
Each block is polynomial of bidegree at most $(1,1)$ in $a,\bar a$.
Dividing one block by its factor defines $B$ entrywise as a rational
function. Its reduced denominators in $\C[a,\bar a]$ divide every
factor since the identities hold on an open set. Each index can be
omitted by some allowed pair, also for the exterior square when
$d\ge3$. Thus the factors have greatest common divisor one and $B$
is polynomial. The degree in $a$ forces $B=0$, contradicting the
identity coefficient. Conjugation excludes the
conjugate types. For $d=2$ the exterior square was trivial.

\paragraph{Real coordinates.}
Only $g\otimes\bar g$ remains at every site. The lifts commute by
interchange and passage to limits. The product module $V^{\otimes n}$
is absolutely irreducible, so evaluation identifies $V_n$ with
$V^{\otimes n}\otimes M_n$ for the real space $M_n$ of intertwiners
from $V^{\otimes n}$ to $V_n$. Indeed evaluation becomes an
isomorphism after complexification by complete reducibility and
Schur's lemma. Product preparation and product
readout intertwine by independence and conditioning. Schur's lemma
therefore gives $i_n X=X\otimes o_n$ and $\pi_n=\id\otimes v_n$
with $v_n(o_n)=1$. Scalar rescaling supplies all invertible
congruences. For $N=1$ the isolated action already gives the claim. At width two this evaluation identification and that of \cite[Theorem~10]{qr11} use the same lifts. They therefore differ by $I\otimes S$ with $S$ an invertible map of multiplicity spaces. In particular the vector $c$ in Lemma~\ref{lem:copies} is transported by $S$ and the row $v_2$ by $S^{-1}$ on its right, so $v_2(c)=0$ is unchanged.

\end{document}